\documentclass[12pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{amsrefs}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\comp}{\complement}
\newcommand{\Aff}{\overrightarrow{\mathrm{GL}}}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Per}{Per}
\newcommand{\e}{\mathrm{e}}
\let\oldi\i
\renewcommand{\i}{\ifmmode\mathrm{i}\else\oldi\fi}

\title[Fourier criteria and punctured-interval sumsets in $\Z/2k\Z$]
{Fourier Criteria, Punctured Intervals, and Affine Rigidity for Sumsets in $\Z/2k\Z$}
\author{Octavio A. Agustín-Aquino}
\address{Instituto de Física y Matemáticas\\Universidad Tecnológica de la Mixteca\\Huajuapan de León, Oaxaca, México}
\email{octavioalberto@mixteco.utm.mx}
\date{December 28th, 2026}

\begin{document}

\begin{abstract}
We unify and sharpen the Fourier, boundary-cut, and affine-rigidity arguments available for the following sumset problem in $\Z/2k\Z$: for $A\subseteq\Z/2k\Z$ of cardinality $k$, determine when
\[
A+v\cdot\comp A=
\begin{cases}
\Z/2k\Z, & v\in(\Z/2k\Z)^{\times}\setminus\{-1\},\\
(\Z/2k\Z)\setminus\{0\}, & v=-1.
\end{cases}
\]

An exact sum-of-squares identity for the representation function yields a Fourier-modulus criterion, a single-coefficient test, and an exact link between the Fourier modulus defect and the additive-energy gap. For intervals punctured by $s$ holes, comparison of the first and third Fourier frequencies gives the closed-form threshold
$k\ge \frac{\pi}{4}\bigl(3s+\sqrt{12s^{2}+3}\bigr)$,
which is within $0.054\%$ of the exact asymptotic slope; for an antipodal hole set $A_H$ with $H\subseteq I=\{0,\ldots,k-1\}$ and $|H|=r$, we give the exact spectrum, a uniform spectral-separation bound for $k\ge 10r$, and an exact reflection-symmetry test. Boundary-cut estimates give a complete classification of all single swapped holes (in particular the sharp threshold $k\ge8$ for the principal example), a finite-support theorem, and a proof of the infinite $(m-1,m,m+1)$ obstruction family. We also prove the sharp Ruzsa-distance bound $7k/4$, compute the exact additive energy of single-hole antipodal sets, and establish the endpoint Fourier estimate $|E_v(\lambda)|\le k/2-1$ for $v\ne-1$ by affine rigidity.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:introduction}

Let $k\ge3$, let $G=\Z/2k\Z$ be the cyclic group of order $2k$, and let $(\Z/2k\Z)^{\times}$ be its unit group. For $u\in G$ and $w\in(\Z/2k\Z)^{\times}$, put
\[
e_{u,w}:G\longrightarrow G,\qquad e_{u,w}(x)=wx+u,
\]
so that $\Aff(\Z/2k\Z)=\{e_{u,w}:u\in G,\ w\in(\Z/2k\Z)^{\times}\}$ is the affine automorphism group of $G$. For $A\subseteq G$, write $\comp A=G\setminus A$ and $v\cdot\comp A=\{vy:y\in\comp A\}$.

The question studied here, Question~1.2 of Agust\'in-Aquino~\cite{Agustin2017}, asks when a subset $A\subseteq\Z/2k\Z$ of cardinality $k$ has the sumset property
\begin{equation}\label{eq:SP}
A+v\cdot\comp A=
\begin{cases}
\Z/2k\Z, & v\in(\Z/2k\Z)^{\times}\setminus\{-1\},\\
(\Z/2k\Z)\setminus\{0\}, & v=-1.
\end{cases}
\end{equation}

The principal test case in~\cite{Agustin2017} is
\begin{equation}\label{eq:special-A}
A=\{0,1\}\cup\{3,4,\ldots,k-1\}\cup\{k+2\}\subseteq\Z/2k\Z.
\end{equation}

It admits two useful descriptions. With the half-interval $I=\{0,1,\ldots,k-1\}$ and the one-point hole set $H=\{2\}$, it is the antipodal swapped-hole set
\[
A=A_{\{2\}}:=(I\setminus H)\cup(H+k),
\qquad \comp A=A+k.
\]

Inside the interval $J=\{0,1,\ldots,k+2\}$ it is also the interval punctured by the three holes $\{2,k,k+1\}$.

In the mathematical counterpoint setting of \cite{Mazzola2002}, we call a self-complementary half-sized subset $A\subseteq\Z/2k\Z$ with trivial affine stabiliser a \emph{strong dichotomy}; when $\comp A=A+k$, the polarity $e_{k,1}$ maps $A$ to $\comp A$. The following equivalence shows that the present problem is exactly the question of triviality of the affine stabiliser on a self-complementary half-set.

\begin{lemma}[Sumset--stabiliser equivalence]\label{lem:stabiliser}
For every $A\subseteq\Z/2k\Z$, every $v\in(\Z/2k\Z)^{\times}$, and every $u\in\Z/2k\Z$,
\[
u\notin A+v\cdot\comp A
\quad\Longleftrightarrow\quad
e_{u,-v}(A)=A.
\]

Consequently, \eqref{eq:SP} holds if and only if
$\Stab_{\Aff(\Z/2k\Z)}(A)=\{e_{0,1}\}$.
Moreover, writing $\Per(A)=\{t\in\Z/2k\Z:A+t=A\}$ for the period subgroup,
\[
A-\comp A=(\Z/2k\Z)\setminus\Per(A).
\]
\end{lemma}

\begin{proof}
We have $u\notin A+v\cdot\comp A$ if and only if $u-vy\notin A$ for all $y\in\comp A$, i.e.\ $e_{u,-v}(\comp A)\subseteq\comp A$. Since $-v$ is a unit, $e_{u,-v}$ is a bijection of $G$; hence this is equivalent to $e_{u,-v}(\comp A)=\comp A$, and therefore to $e_{u,-v}(A)=A$. Thus a missing element for some multiplier $v$ corresponds exactly to a nonidentity affine stabiliser: the identity map corresponds to $u=0$ and $v=-1$, where $0$ is always absent from $A-\comp A$. Putting $v=-1$ also identifies the missing elements of $A-\comp A$ with the periods of $A$, proving $A-\comp A=(\Z/2k\Z)\setminus\Per(A)$.
\end{proof}

The results of this paper that answer questions posed in \cite{Agustin2017} should be distinguished from the classical theory of
critical pairs.  Kemperman~\cite{Kemperman1960} gives a recursive structural
description of finite pairs $(A,B)$ with $|A+B|\le |A|+|B|-1$, while
Lev~\cite{Lev2006} develops a dual form of that description and treats, in
particular, complementary aperiodic subsets $H_1,H_2$ of a finite subgroup
with $H_1-H_2=H\setminus\{0\}$.  Neither result imposes $A+A=\Z/2k\Z$,
tests affine stabilisers for all unit multipliers, or yields the sharp
estimates obtained here.  Likewise, Olson's theorem~\cite{Olson1984} gives
$|A+B|\ge 3k/2$ in the generating situation, but does not exploit
$A+A=\Z/2k\Z$ to reach $7k/4$.  In fact, if $A+B\ne\Z/2k\Z$,
half cardinality alone implies
$B=\lambda-\comp A$ and
$A+B=\lambda+((\Z/2k\Z)\setminus\Per(A))$;
passing to the quotient by $\Per(A)$ rules out quotient orders
$2,4,6$ and gives $|A+B|\ge 7k/4$.  Thus the sharp bound is an additional
elementary observation rather than a direct corollary of critical-pair
theory.  The symmetry-side question has an earlier counterpoint antecedent in
\cite{Agustin2009}.

The classical $L^2$ trigonometric bound (in the framework of additive combinatorics~\cite{TaoVu2006}) matches the main term in the Fourier expansion of the representation function and therefore leaves no margin to exclude a zero value. The central observation of this paper is that the exact quadratic expansion separates the frequency pair $(1,v)$ sharply and makes the denominator and the symmetry obstructions visible. Section~\ref{sec:fourier} develops the exact criterion, the single-coefficient test, and the additive-energy identity. Section~\ref{sec:holes} treats non-antipodal punctured intervals and antipodal hole sets. Section~\ref{sec:boundary} introduces the boundary-cut function and gives the sharp single-hole classification and finite-hole theorem. Section~\ref{sec:auxiliary} resolves the Ruzsa-distance and additive-energy questions and proves the endpoint estimate $|E_v(\lambda)|\le k/2-1$ for the special set~\eqref{eq:special-A}.

\section{Fourier criteria and additive energy}\label{sec:fourier}

Put $\zeta=\e^{\pi\i/k}=\e^{2\pi\i/(2k)}$. For $A\subseteq\Z/2k\Z$, define its unnormalised Fourier sum by
\[
S_A(\xi):=\sum_{a\in A}\zeta^{\xi a},\qquad \xi\in\Z/2k\Z.
\]

Thus $S_A(0)=|A|$. For $\xi\ne0$ one has
\[
S_{\comp A}(\xi)=-S_A(\xi)
\qquad\text{and}\qquad
S_{v\cdot\comp A}(\xi)=-S_A(v\xi).
\]

Let
\[
r_{A+v\cdot\comp A}(\lambda)
:=|\{(a,y)\in A\times\comp A:a+vy\equiv\lambda\pmod{2k}\}|.
\]

\begin{theorem}[Exact Fourier criterion]\label{thm:exact-fourier}
For every $A\subseteq\Z/2k\Z$ with $|A|=k$, every $v\in(\Z/2k\Z)^{\times}$, and every $\lambda\in\Z/2k\Z$,
\begin{equation}\label{eq:squares}
\begin{aligned}
r_{A+v\cdot\comp A}(\lambda)
&=\frac{1}{4k}\sum_{\xi=1}^{2k-1}
\left|S_A(\xi)-\overline{S_A(v\xi)}\,\zeta^{\xi\lambda}\right|^{2}  \\
&\ge \frac{1}{4k}\sum_{\xi=1}^{2k-1}
\bigl(|S_A(\xi)|-|S_A(v\xi)|\bigr)^{2}.
\end{aligned}
\end{equation}

In particular, define
\[
\Delta_v(A):=\sum_{\xi=1}^{2k-1}
\bigl(|S_A(\xi)|-|S_A(v\xi)|\bigr)^{2}.
\]

Then:
\begin{enumerate}
\item If $v\in(\Z/2k\Z)^{\times}\setminus\{\pm1\}$ and $\Delta_v(A)>0$, then $A+v\cdot\comp A=\Z/2k\Z$.
\item For $v=-1$, one has
\[
r_{A-\comp A}(\lambda)=\frac1k\sum_{\xi=1}^{2k-1}
|S_A(\xi)|^2\sin^2\left(\frac{\pi\xi\lambda}{2k}\right),
\]
and $A-\comp A=(\Z/2k\Z)\setminus\{0\}$ if and only if
\[
\gcd\bigl(\{2k\}\cup\{\xi\in\{1,\ldots,2k-1\}:S_A(\xi)\ne0\}\bigr)=1.
\]

In particular, $S_A(1)\ne0$ suffices.
\item For $v=+1$, one has $r_{A+\comp A}(\lambda)=0$ if and only if
\[
S_A(\xi)\,\e^{-\pi\i\xi\lambda/(2k)}\in\R
\qquad\text{for every }\xi\in\{1,\ldots,2k-1\}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
By orthogonality of characters on $\Z/2k\Z$ and the values at $\xi=0$,
\[
\begin{aligned}
r_{A+v\cdot\comp A}(\lambda)
&=\frac{1}{2k}\sum_{\xi=0}^{2k-1}
S_A(\xi)S_{v\cdot\comp A}(\xi)\zeta^{-\xi\lambda}\\
&=\frac{k}{2}-\frac{1}{2k}\sum_{\xi=1}^{2k-1}
S_A(\xi)S_A(v\xi)\zeta^{-\xi\lambda}.
\end{aligned}
\]

By Parseval's identity, $\sum_{\xi=0}^{2k-1}|S_A(\xi)|^2=2k|A|=2k^2$, so
$\sum_{\xi=1}^{2k-1}|S_A(\xi)|^2=k^2$; since $\xi\mapsto v\xi$ permutes the nonzero residues, also $\sum_{\xi=1}^{2k-1}|S_A(v\xi)|^2=k^2$. Hence
\[
\frac{k}{2}=\frac{1}{4k}\sum_{\xi=1}^{2k-1}
\bigl(|S_A(\xi)|^2+|S_A(v\xi)|^2\bigr).
\]

Expanding the squares in~\eqref{eq:squares} and taking real parts gives the equality there, and the inequality follows from $|a-b|\ge ||a|-|b||$.

For item~2, use $S_A(-\xi)=\overline{S_A(\xi)}$ and
$1-\cos(\pi\xi\lambda/k)=2\sin^2(\pi\xi\lambda/(2k))$. The sum vanishes for a given $\lambda$ precisely when $2k\backslash\xi\lambda$ for every support frequency $\xi$; this holds only for $\lambda\equiv0\pmod{2k}$ exactly when the stated gcd is $1$. Item~3 follows by requiring every summand in~\eqref{eq:squares} for $v=1$ to vanish.
\end{proof}

Thus, for $v\ne\pm1$, any strict asymmetry of the Fourier modulus spectrum suffices. The two remaining multipliers are structurally different: $v=-1$ tests translations, and $v=+1$ tests reflections. Note that $\Delta_{-1}(A)=0$ always, since $|S_A(-\xi)|=|S_A(\xi)|$; likewise $\Delta_{+1}(A)=0$ identically.

\subsection{A single-coefficient test}

\begin{theorem}[Single-coefficient criterion]\label{thm:single-coefficient}
Let $A\subseteq\Z/2k\Z$ have cardinality $k$, and let $\xi_0\in(\Z/2k\Z)^{\times}$. Suppose that
\[
|S_A(\xi_0)|>\frac{k}{2}
\qquad\text{and}\qquad
S_A(\xi_0)^{2k}\notin\R .
\]

Then $A$ satisfies~\eqref{eq:SP}.
\end{theorem}

\begin{proof}
Dilation of $A$ by a unit preserves~\eqref{eq:SP}, and $S_{\xi_0A}(1)=S_A(\xi_0)$; thus we may assume $\xi_0=1$.

For $v\in(\Z/2k\Z)^{\times}\setminus\{\pm1\}$, the four frequencies $1,-1,v,-v$ are pairwise distinct modulo $2k$. Parseval gives
\[
2|S_A(1)|^2+2|S_A(v)|^2
\le \sum_{\xi=1}^{2k-1}|S_A(\xi)|^2=k^2.
\]

Since $|S_A(1)|>k/2$, this forces $|S_A(v)|<k/2<|S_A(1)|$, so $\Delta_v(A)>0$ and item~1 of Theorem~\ref{thm:exact-fourier} applies.

For $v=-1$, if $u\notin A-\comp A$, Lemma~\ref{lem:stabiliser} gives $A+u=A$. Taking the first Fourier coefficient yields $S_A(1)=\zeta^uS_A(1)$; since $S_A(1)\ne0$, we get $u\equiv0\pmod{2k}$. Because $A\cap\comp A=\emptyset$, one has $0\notin A-\comp A$, and hence $A-\comp A=(\Z/2k\Z)\setminus\{0\}$.

For $v=+1$, if $u\notin A+\comp A$, then $u-A=A$ and
\[
S_A(1)=\zeta^u\,\overline{S_A(1)}.
\]

Multiplying by $S_A(1)$ gives
$S_A(1)^2=\zeta^u|S_A(1)|^2$; raising to the $k$-th power,
\[
S_A(1)^{2k}=\zeta^{uk}|S_A(1)|^{2k}=(-1)^u|S_A(1)|^{2k}\in\R,
\]
a contradiction.
\end{proof}

\begin{remark}[The unbroken half-interval]\label{rem:half-interval}
For $I=\{0,\dots,k-1\}$ one has
\[
|S_I(1)|=\frac{1}{\sin(\pi/(2k))}>\frac{k}{2}
\]
for every $k\ge1$, so the size condition holds. However $I$ is symmetric under $x\mapsto k-1-x$, so the phase condition fails and indeed $I$ does not satisfy~\eqref{eq:SP}. A small non-palindromic hole configuration both retains the size lower bound and moves the phase away from the $2k$-th roots of unity.
\end{remark}

\subsection{The Fourier-modulus defect and additive energy}

Recall \cite{TaoVu2006}*{Definition 2.8 and Lemma 2.9, pp.~61--62} that the additive energy of $U,V\subseteq\Z/2k\Z$ is
$E(U,V)=\sum_{\lambda}r_{U+V}(\lambda)^2$.

\begin{proposition}[Energy-gap identity]\label{prop:energy-gap}
Let $A\subseteq\Z/2k\Z$ with $|A|=k$ and let $v\in(\Z/2k\Z)^{\times}$. Then
\begin{equation}\label{eq:energy-gap}
E(A,A)-E(A,v\cdot\comp A)
=\frac{1}{4k}\sum_{\xi=1}^{2k-1}
\Bigl(|S_A(\xi)|^2-|S_A(v\xi)|^2\Bigr)^2\ge0.
\end{equation}
Moreover,
\begin{equation}\label{eq:energy-defect}
E(A,A)-E(A,v\cdot\comp A)\le k\,\Delta_v(A),
\end{equation}
and consequently
\begin{equation}\label{eq:energy-suff}
r_{A+v\cdot\comp A}(\lambda)\ge
\frac{E(A,A)-E(A,v\cdot\comp A)}{4k^2}
\qquad(\lambda\in\Z/2k\Z).
\end{equation}

In particular, if $E(A,A)>E(A,v\cdot\comp A)$, then $A+v\cdot\comp A=\Z/2k\Z$.
\end{proposition}

\begin{proof}
For $U,V$ with $|U|=|V|=k$, Fourier inversion and Parseval give
\[
E(U,V)=\frac{1}{2k}\sum_{\xi=0}^{2k-1}|S_U(\xi)|^2|S_V(\xi)|^2
=\frac{k^3}{2}+\frac{1}{2k}\sum_{\xi=1}^{2k-1}|S_U(\xi)|^2|S_V(\xi)|^2.
\]

Apply this with $(U,V)=(A,A)$ and $(U,V)=(A,v\cdot\comp A)$, where
$|S_{v\cdot\comp A}(\xi)|=|S_A(v\xi)|$ for $\xi\ne0$. Since $\xi\mapsto v\xi$ permutes the nonzero frequencies, writing $a_\xi=|S_A(\xi)|^2$ and $b_\xi=|S_A(v\xi)|^2$,
we have
\[
\sum_{\xi\ne0} b_\xi^2
=\sum_{\xi\ne0} |S_A(v\xi)|^4
=\sum_{\xi\ne0} a_\xi^2.
\]

Therefore
\[
\begin{aligned}
\sum_{\xi\ne0}(a_\xi^2-a_\xi b_\xi)
&=\frac12\sum_{\xi\ne0}
\Bigl[(a_\xi^2-a_\xi b_\xi)+(b_\xi^2-b_\xi a_\xi)\Bigr]\\
&=\frac12\sum_{\xi\ne0}(a_\xi-b_\xi)^2.
\end{aligned}
\]

This proves~\eqref{eq:energy-gap}. Since $|S_A(\eta)|\le k$ for every $\eta$,
\[
\Bigl||S_A(\xi)|^2-|S_A(v\xi)|^2\Bigr|
\le 2k\,\bigl||S_A(\xi)|-|S_A(v\xi)|\bigr|,
\]
which gives~\eqref{eq:energy-defect}. Combining it with Theorem~\ref{thm:exact-fourier} gives~\eqref{eq:energy-suff}.
\end{proof}

\begin{remark}
For $v=-1$ the energy gap~\eqref{eq:energy-gap} vanishes identically because $|S_A(-\xi)|=|S_A(\xi)|$. Thus the energy test concerns $v\ne\pm 1$; the aperiodicity item of Theorem~\ref{thm:exact-fourier} is needed for $v=-1$.
\end{remark}

\section{Hole perturbations}\label{sec:holes}

\subsection{Non-antipodal punctured intervals}

Let $s\ge1$, let $J=\{0,1,\ldots,k+s-1\}\subseteq\Z/2k\Z$ (with $k+s\le2k$), and let
\[
A=J\setminus R,\qquad
R\subseteq\{1,2,\ldots,k+s-2\},\qquad |R|=s.
\]

For odd $\xi$, summing the geometric progression gives
\[
|S_J(\xi)|
=\left|\frac{1-\zeta^{\xi(k+s)}}{1-\zeta^\xi}\right|
=\frac{\left|\cos\left(\frac{\pi\xi s}{2k}\right)\right|}
{\left|\sin\left(\frac{\pi\xi}{2k}\right)\right|}.
\]

In particular,
\[
|S_J(1)|=\frac{\cos(\pi s/(2k))}{\sin(\pi/(2k))}
\]
whenever $k>s$. Since $S_A(\xi)=S_J(\xi)-\sum_{r\in R}\zeta^{\xi r}$,
\[
\bigl||S_A(\xi)|-|S_J(\xi)|\bigr|\le s.
\]

For $v\in(\Z/2k\Z)^{\times}\setminus\{\pm1\}$, write
$\|v\|:=\min(v\bmod 2k,\,2k-(v\bmod 2k))$. Then $3\le\|v\|\le k-1$ is odd, and
\[
|S_J(v)|\le\csc\left(\frac{3\pi}{2k}\right).
\]

Thus $|S_A(1)|>|S_A(v)|$ for every $v\in(\Z/2k\Z)^{\times}\setminus\{\pm1\}$ whenever
\begin{equation}\label{eq:punctured-criterion}
\frac{\cos\left(\frac{\pi s}{2k}\right)}
{\sin\left(\frac{\pi}{2k}\right)}
-\frac{1}{\sin\left(\frac{3\pi}{2k}\right)}>2s.
\end{equation}

\begin{theorem}[Closed-form threshold for punctured intervals]\label{thm:punctured-threshold}
For every integer $s\ge1$, the strict inequality~\eqref{eq:punctured-criterion} holds for every integer
\begin{equation}\label{eq:k0}
k\ge k_0(s):=\frac{\pi}{4}\left(3s+\sqrt{12s^{2}+3}\right).
\end{equation}

In particular it holds whenever
\[
k\ge \frac{\pi(3+2\sqrt3)}{4}\,s+\frac{\pi\sqrt3}{16s}.
\]
\end{theorem}

\begin{proof}
Put $x=\pi/(2k)$. Since $s\ge1$, the hypothesis implies
$k\ge\frac{\pi}{4}(3+\sqrt{15})>5.39$, so $k\ge6$ and $0<x\le\pi/12$. Using $\sin(3x)=\sin x\,(3-4\sin^2(x))$, we factor
\[
\frac{\cos(sx)}{\sin x}-\frac{1}{\sin(3x)}
=\frac{1}{\sin x}\left[\cos(sx)-\frac{1}{3-4\sin^2(x)}\right].
\]

Now
\begin{equation}\label{eq:cos}
 \cos(sx)>1-\frac12s^2x^2.
\end{equation}
and also, for $0<x\le\pi/12$,
$\sin^2(x)\le\sin^2(\pi/12)=(2-\sqrt3)/4<1/12$, thus $3(3-4\sin^2(x))>8$ and hence
\begin{equation}\label{eq:rec_sin}
\frac{1}{3-4\sin^2x}
=\frac13+\frac{4\sin^2(x)}{3(3-4\sin^2(x))}
<\frac13+\frac12\sin^2(x)
<\frac13+\frac12x^2.
\end{equation}

Subtracting \eqref{eq:cos} and \eqref{eq:rec_sin}, we get
\[
\cos(sx)-\frac{1}{3-4\sin^2(x)}
>\frac23-\frac{s^2+1}{2}x^2.
\]

The inequality $\frac1x\bigl(\frac23-\frac{s^2+1}{2}x^2\bigr)\ge2s$ rearranges to
\[
16k^2-24\pi sk-3\pi^2(s^2+1)\ge0,
\]
whose positive root is $k_0(s)$. Since $\sin (x)<x$, the bracket divided by $\sin(x)$ exceeds $2s$. The last sufficient bound follows from
$\sqrt{12s^2+3}=2\sqrt3\,s\sqrt{1+1/(4s^2)}
<2\sqrt3\,s+\sqrt3/(4s)$.
\end{proof}

As $s\to\infty$, the exact asymptotic slope of~\eqref{eq:punctured-criterion} is the unique positive solution $\alpha_*\approx5.074185$ of
\[
\alpha\left(\cos\frac{\pi}{2\alpha}-\frac13\right)=\pi,
\]
whereas Theorem~\ref{thm:punctured-threshold} gives
$\alpha_0=\frac{\pi(3+2\sqrt3)}{4}\approx5.076894$, an overshoot of less than $0.054\%$. Table~\ref{tab:thresholds} compares $\lceil k_0(s)\rceil$ with the minimal integer satisfying~\eqref{eq:punctured-criterion}.

\begin{table}[htbp]
\caption{Closed-form threshold versus the exact minimal integer $k_{\min}(s)$ satisfying~\eqref{eq:punctured-criterion}.}
\label{tab:thresholds}
\centering
\begin{tabular}{cccc}
\toprule
Holes $s$ & $k_0(s)$ & $\lceil k_0(s)\rceil$ & Exact $k_{\min}(s)$ \\
\midrule
1  & 5.3980  & 6  & 6  \\
2  & 10.3213 & 11 & 11 \\
3  & 15.3433 & 16 & 16 \\
4  & 20.3923 & 21 & 21 \\
10 & 50.8029 & 51 & 51 \\
\bottomrule
\end{tabular}
\end{table}

\begin{corollary}[Palindromic punctured intervals]\label{cor:punctured-palindromic}
Let $s\ge1$, let $R\subseteq\{1,\ldots,k+s-2\}$ have cardinality $s$, and let $A=\{0,\ldots,k+s-1\}\setminus R\subseteq\Z/2k\Z$. For every $k\ge k_0(s)$, the set $A$ satisfies~\eqref{eq:SP} if and only if $R$ is not palindromic inside $\{0,\ldots,k+s-1\}$, i.e.
\[
(k+s-1)-R\ne R.
\]
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:punctured-threshold}, $|S_A(1)|>|S_A(v)|$ for every $v\in(\Z/2k\Z)^{\times}\setminus\{\pm1\}$, and in particular $S_A(1)\ne0$. Theorem~\ref{thm:exact-fourier} settles all $v\ne+1$.

For $v=+1$, note that
$\comp A=R\cup\{k+s,\ldots,2k-1\}$. The block $B=\{k+s,\ldots,2k-1\}$ has length $k-s$, whereas every contiguous run contained in $R$ has length at most $s$. Since $k_0(s)>2s$, $B$ is the unique longest run of $\comp A$. Any reflection fixing $\comp A$ must preserve $B$, which forces its axis to be
$\lambda=(k+s)+(2k-1)\equiv k+s-1\pmod{2k}$. Hence it fixes $A$ if and only if $(k+s-1)-R=R$.
\end{proof}

\begin{remark}[The weaker single-coefficient threshold]\label{rem:single-coeff-punctured}
If one only requires $|S_A(1)|>k/2$, the same estimates give the weaker sufficient condition
$\cos(\pi s/(2k))/\sin(\pi/(2k))>k/2+s$, valid for
\[
k\ge \frac{\pi\bigl(1+\sqrt{3-\pi/2}\bigr)}{4-\pi}\,s
\approx8.03505\,s.
\]

The reflection argument in the proof of Corollary~\ref{cor:punctured-palindromic} then still settles $v=+1$. This is superseded by the two-frequency threshold $k_0(s)\approx5.077s$.
\end{remark}

\subsection{Antipodal hole sets}

Let $I=\{0,1,\ldots,k-1\}$ and let $H\subseteq I$ with $|H|=r\ge1$. Put
\[
A_H:=(I\setminus H)\cup(H+k).
\]
Then always $\comp A_H=A_H+k$.

\begin{lemma}[Exact spectrum of an antipodal hole set]\label{lem:spectrum-AH}
Let $\theta_\xi=\pi\xi/(2k)$. Then:
\begin{enumerate}
\item $S_{A_H}(\xi)=0$ for every nonzero even $\xi\in\Z/2k\Z$.
\item For every odd $\xi$,
\begin{equation}\label{eq:odd-mode}
S_{A_H}(\xi)
=\e^{-\i\theta_\xi}\left(
\frac{\i}{\sin\theta_\xi}
-2\sum_{h\in H}\e^{\i(2h+1)\theta_\xi}
\right).
\end{equation}
Consequently,
\begin{equation}\label{eq:odd-bounds}
\frac{1}{|\sin\theta_\xi|}-2r
\le |S_{A_H}(\xi)|
\le \frac{1}{|\sin\theta_\xi|}+2r.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Since $1_{A_H}(x)+1_{A_H}(x+k)=1$, taking Fourier sums at $\xi\ne0$ yields $(1+(-1)^\xi)S_{A_H}(\xi)=0$, proving (1). For odd $\xi$,
\[
S_{A_H}(\xi)=\sum_{x=0}^{k-1}\zeta^{\xi x}-2\sum_{h\in H}\zeta^{\xi h}
=\frac{2}{1-\zeta^\xi}-2\sum_{h\in H}\zeta^{\xi h}.
\]

Now $\zeta^\xi=\e^{2\i\theta_\xi}$, so $2/(1-\zeta^\xi)=\i\e^{-\i\theta_\xi}/\sin\theta_\xi$; factoring $\e^{-\i\theta_\xi}$ gives~\eqref{eq:odd-mode}, and the triangle inequality gives~\eqref{eq:odd-bounds}.
\end{proof}

\begin{proposition}[Uniform spectral separation for antipodal holes]\label{prop:r-hole-spectral}
Let $r\ge1$. If
\begin{equation}\label{eq:csc-r}
\csc\left(\frac{\pi}{2k}\right)
-\csc\left(\frac{3\pi}{2k}\right)>4r,
\end{equation}
then
\[
|S_{A_H}(1)|>|S_{A_H}(v)|
\qquad\text{for every }v\in(\Z/2k\Z)^{\times}\setminus\{\pm1\}
\]
and for every $H\subseteq I$ of cardinality $r$. Also $S_{A_H}(1)\ne0$. Condition~\eqref{eq:csc-r} holds in particular for all $k\ge10r$ and for all $k\ge3\pi r+1$.
\end{proposition}

\begin{proof}
For $v\in(\Z/2k\Z)^{\times}\setminus\{\pm1\}$, put
\[
 \|v\|=\min(v\bmod2k,\,2k-(v\bmod2k)).
\]

Then $3\le\|v\|\le k-1$ is odd, so $\sin(\theta_{\|v\|})\ge\sin(3\theta_1)$ where $\theta_1=\pi/(2k)$. By~\eqref{eq:odd-bounds},
\[
|S_{A_H}(1)|-|S_{A_H}(v)|
\ge \csc(\theta_1)-\csc(3\theta_1)-4r.
\]

Using $\csc (x)-\csc(3x)=2\cos(2x)/\sin(3x)$, condition~\eqref{eq:csc-r} gives strict separation. It also gives $\csc(\theta_1)>4r$, whence $|S_{A_H}(1)|\ge\csc(\theta_1)-2r>2r>0$.

For the sufficient bounds, write $x=\theta_1$. Since $\sin(3x)<3x$,
\[
\csc(x)-\csc(3x)=\frac{2\cos(2x)}{\sin(3x)}
>\frac{2\cos(2x)}{3x}
=\frac{4k\cos(\pi/k)}{3\pi}.
\]

If $k\ge10r$, then $k\ge10$ and
$\frac{4\cos(\pi/k)}{3\pi}\ge\frac{4\cos(\pi/10)}{3\pi}>0.4$, so the right-hand side exceeds $0.4k\ge4r$. If $k\ge3\pi r+1$, then $k\ge11$ and
$\cos(\pi/k)\ge1-\pi^2/(2k^2)\ge1-1/k$ (as $k\ge\pi^2/2$), so
\[
\frac{4k\cos(\pi/k)}{3\pi}
\ge\frac{4(k-1)}{3\pi}\ge4r.\qedhere
\]
\end{proof}

The spectral gap leaves only the reflection multiplier $v=+1$. We record the exact criterion for an antipodal hole set. Write $\varepsilon_H(y)=1_H(y)$ for $y\in\Z/k\Z$, where the right-hand side is evaluated at the representative of $y$ within $\{0,1,\dots,k-1\}$.

\begin{lemma}[Reflection criterion for $A_H$]\label{lem:reflection-AH}
Let $\lambda\in\Z/2k\Z$ be written as $\lambda=a+\eta k$ with $0\le a\le k-1$ and $\eta\in\{0,1\}$. The reflection $e_{\lambda,-1}$ stabilises $A_H$ if and only if, for every $x\in\{0,1,\ldots,k-1\}$,
\[
\varepsilon_H(a-x\bmod k)=
\begin{cases}
\varepsilon_H(x)\oplus\eta, & 0\le x\le a,\\[2mm]
\varepsilon_H(x)\oplus\eta\oplus1, & a<x\le k-1,
\end{cases}
\]
where $\oplus$ denotes addition modulo $2$.
\end{lemma}

\begin{proof}
The unique element of $A_H$ above the residue $x\in\Z/k\Z$ is $x+k\varepsilon_H(x)$: on the one hand, if $x\notin H$, then $x\in I\setminus H\subset A_H$, while $x+k\notin A_H$, so the unique lift in $A_H$ is $x=x+k\cdot 0$; on the other hand, if $x\in H$, then $x\notin A_H$ (it was removed from $I$) but $x+k\in H+k\subset A_H$, so the unique lift is $x+k=x+k\cdot 1$.

Applying $e_{\lambda,-1}$ gives
\[
\lambda-x-k\varepsilon_H(x)\pmod{2k}.
\]

If $x\le a$, then $\lambda-x=(a-x)+\eta k$; if $x>a$, writing $y=a-x+k$, one has $\lambda-x=y+(\eta-1)k$. Reducing the coefficient of $k$ modulo $2$ yields the displayed conditions.
\end{proof}

\begin{corollary}[When spectral separation gives the sumset property]\label{cor:r-hole-SP}
Suppose $|H|=r\ge1$ and condition~\eqref{eq:csc-r} holds (for instance $k\ge10r$ or $k\ge3\pi r+1$). Then:
\begin{enumerate}
\item $A_H+v\cdot\comp A_H=\Z/2k\Z$ for every $v\in(\Z/2k\Z)^{\times}\setminus\{\pm 1\}$ and $A_{H}-\comp A_{H}=(\Z/2k\Z)\setminus\{0\}$.
\item $A_H$ satisfies~\eqref{eq:SP} if and only if no $\lambda\in\Z/2k\Z$ satisfies the reflection condition of Lemma~\ref{lem:reflection-AH}; equivalently, if and only if no reflection $e_{\lambda,-1}$ stabilises $A_H$.
\item Under that same absence of reflections, $A_H$ is a strong dichotomy and $e_{k,1}$ is its unique polarity.
\end{enumerate}
\end{corollary}

\begin{proof}
Proposition~\ref{prop:r-hole-spectral} settles all $v\ne\pm1$ in Theorem~\ref{thm:exact-fourier}, and $S_{A_H}(1)\ne0$ settles $v=-1$. For $v=+1$, the missing elements are precisely the reflections $e_{\lambda,-1}$ stabilizing $A_H$, by Lemma~\ref{lem:stabiliser}. If no reflection stabilises $A_H$, the stabiliser is trivial and the claim about the polarity follows from $\comp A_H=A_H+k$.
\end{proof}

\begin{remark}\label{rem:universal-caveat}
The spectral separation alone does not imply the sumset property for arbitrary $H$: the reflection multiplier $v=+1$ must also be excluded. Indeed, if $H$ is palindromic in $I$, i.e.\ $(k-1)-H=H$, then $e_{k-1,-1}$ stabilises $A_H$ for every $k$, although the spectral gap holds whenever condition~\eqref{eq:csc-r} does. Lemma~\ref{lem:reflection-AH} describes all remaining reflection possibilities; in particular, non-palindromicity with respect to $k-1-x$ alone is not necessary in general because reflections with shifted axes can occur.
\end{remark}

For palindromic $H$, the exact modulus spectrum can be written without absolute phases as follows.

\begin{proposition}[Palindromic holes]\label{prop:palindromic}
Let $H\subseteq I$ satisfy $H=(k-1)-H$, and write
\[
H=H_-\sqcup H_0\sqcup\bigl((k-1)-H_-\bigr),
\]
where $H_-=\{h\in H:2h<k-1\}$ and $H_0$ is either empty or the singleton $\{(k-1)/2\}$ when $k$ is odd. Put $\epsilon_0=|H_0|$. For every odd $\xi$,
\begin{equation}\label{eq:palindromic-mode}
|S_{A_H}(\xi)|
=\left|
\csc(\theta_\xi)
-4\sum_{h\in H_-}\sin\bigl((2h+1)\theta_\xi\bigr)
-2\epsilon_0(-1)^{(\xi-1)/2}
\right|.
\end{equation}

Consequently $e_{k-1,-1}(A_H)=A_H$, so $A_H$ never satisfies~\eqref{eq:SP}.
\end{proposition}

\begin{proof}
In~\eqref{eq:odd-mode}, pair $h$ with $k-1-h$. Since $\zeta^{\xi k}=(-1)^\xi=-1$ for odd $\xi$,
\[
\e^{\i(2h+1)\theta_\xi}+\e^{\i(2(k-1-h)+1)\theta_\xi}
=\e^{\i(2h+1)\theta_\xi}-\e^{-\i(2h+1)\theta_\xi}
=2\i\sin\bigl((2h+1)\theta_\xi\bigr).
\]

The middle point, when present, contributes $\e^{\i k\theta_\xi}=\i(-1)^{(\xi-1)/2}$. Substitution in~\eqref{eq:odd-mode} gives~\eqref{eq:palindromic-mode}. The reflection $x\mapsto k-1-x$ preserves $I$ and $H$, hence preserves $A_H$; therefore $A_H$ fails~\eqref{eq:SP} by Lemma~\ref{lem:stabiliser}.
\end{proof}

\subsection{Arithmetic-progression holes}

If $H=\{a+jd:0\le j\le r-1\}\subseteq I$ and $\gcd(d,2k)=1$, then the geometric sum in~\eqref{eq:odd-mode} gives, for every odd $\xi$,
\begin{equation}\label{eq:ap-mode}
S_{A_H}(\xi)
=\e^{-\i\theta_\xi}\left(
\frac{\i}{\sin\theta_\xi}
-2\e^{\i(2a+(r-1)d+1)\theta_\xi}
\frac{\sin(rd\theta_\xi)}{\sin(d\theta_\xi)}
\right).
\end{equation}

This exact formula is useful for concrete computations; it also shows why a bound uniform in $r$ cannot be obtained from the triangle inequality alone. For contiguous holes ($d=1$), the quotient
$\sin(r\theta_\xi)/\sin(\theta_\xi)$ can be as large as $\csc(\pi/(2k))$, so the crude estimate degrades linearly in the number of holes; one may use the universal $k\ge10r$ or $k\ge3\pi r+1$ bounds of Proposition~\ref{prop:r-hole-spectral}. In fact no threshold independent of $r$ can hold: for $k=16$ and $H=\{4,5,\ldots,11\}$, formula~\eqref{eq:ap-mode} gives
\[
|S_{A_H}(1)|=(\sqrt2-1)\csc(\tfrac{\pi}{32})
<|S_{A_H}(3)|=(1+\sqrt2)\csc(\tfrac{3\pi}{32}).
\]

Nor does an arithmetic-progression hole set with $k=rd$ necessarily have period $2d$: at $k=6$, $r=2$, $d=3$, $H=\{0,3\}$, one has $A_H=\{1,2,4,5,6,9\}\subseteq\Z/12\Z$, which has no period $6$, and $A_H+7\cdot\comp A_H=(\Z/12\Z)\setminus\{8\}$.

\section{\texorpdfstring{Boundary cuts and sharp small-$k$ classification}{Boundary cuts and sharp small-k classification}}\label{sec:boundary}

For $A\subseteq\Z/2k\Z$ define the boundary-cut function
\[
\partial_A(d):=|A\setminus(A+d)|=|A|-|A\cap(A+d)|
\qquad(d\in\Z/2k\Z).
\]

It satisfies:
\begin{itemize}
\item $\partial_A(-d)=\partial_A(d)$;
\item if $e_{u,w}(A)=A$ with $w\in(\Z/2k\Z)^{\times}$, then
\[
\partial_A(w)=\partial_A(1)
\qquad\text{and}\qquad
\partial_A(w^{-1})=\partial_A(1);
\]
\item for $I=\{0,\ldots,k-1\}$, one has $\partial_I(d)=\|d\|=\min(d\bmod2k,\,2k-(d\bmod2k))$;
\item if $A=A_H=(I\setminus H)\cup(H+k)$ with $|H|=m$, then
\begin{equation}\label{eq:perturb-cut}
\bigl|\partial_{A_H}(d)-\|d\|\bigr|\le2m
\qquad(d\in\Z/2k\Z).
\end{equation}
\end{itemize}

Indeed, the affine invariance follows by applying $x\mapsto wx+u$ to $A\setminus(A+wd)$; and~\eqref{eq:perturb-cut} follows because $A_H$ and $I$ differ in $2m$ elements, so their translated symmetric differences differ by at most $4m$, giving the factor $1/2$ when passing to boundary cuts. Moreover, if $H\subseteq\{1,\ldots,k-2\}$ has $c$ maximal contiguous blocks, then $A_H$ has exactly $2c+1$ circular runs, and hence
\begin{equation}\label{eq:cut-1}
\partial_{A_H}(1)=2c+1.
\end{equation}

\begin{theorem}[Arbitrary finite hole support]\label{thm:finite-holes}
Let $H\subseteq\{1,2,\ldots,M\}$ such that $M=\max H$, $|H|=m\ge1$, and let $c$ be the number of maximal contiguous blocks of $H$. For every
\[
k\ge \max(2M+4,\;M+2m+2c+2),
\]
the set $A_H=(I\setminus H)\cup(H+k)\subseteq\Z/2k\Z$ satisfies~\eqref{eq:SP} if and only if
\[
M-H\ne\{0,1,\ldots,M\}\setminus H.
\]
\end{theorem}

\begin{proof}
Let $v\in(\Z/2k\Z)^{\times}$ and put $s=\|v\|$. Since $v$ is odd, either $s=1$ or $s\ge3$ odd.

\emph{Case 1: $3\le s\le k-1-M$.}
The interval $X=\{M+1,\ldots,k-1\}$ lies in $A_H$ and has length $L=k-1-M\ge s$. Put $Y=\{0,\ldots,L-1\}$. Because $s\le L$, the union $Y+sY$ consists of the blocks $[sj,sj+L-1]$ for $0\le j\le L-1$, which overlap or touch and cover an interval of length $(s+1)(L-1)+1$. Hence
\[
|Y+sY|\ge 4(L-1)+1=4(k-M-2)+1>2k
\]
by $k\ge2M+4$. Thus $Y+vY$ covers all residue classes modulo $2k$ (with the same conclusion for negative $v$, by reversing the interval). Since $X\subseteq A_H$ and $X+k\subseteq\comp A_H$,
\[
A_H+v\cdot\comp A_H\supseteq X+v\cdot(X+k)=vk+(X+vX)=\Z/2k\Z.
\]

\emph{Case 2: $k-M\le s\le k-1$.}
If $e_{u,-v}(A_H)=A_H$, then $\partial_{A_H}(-v)=\partial_{A_H}(1)$. Since $\partial$ is even, $\partial_{A_H}(v)=\partial_{A_H}(1)=2c+1$ by~\eqref{eq:cut-1}. On the other hand, by~\eqref{eq:perturb-cut},
\[
2c+1=\partial_{A_H}(v)\ge s-2m\ge k-M-2m,
\]
which contradicts $k\ge M+2m+2c+2$.

\emph{Case 3: $v=\pm1$.}
Since $k\ge2M+4$, the interval $X$ has length $k-1-M>M$, strictly exceeding every other run of $A_H$ (all of which lie in $\{0,\ldots,M\}\cup(H+k)$ and have length at most $M$). Thus $X$ is the unique longest run. A translation stabilizing $A_H$ must fix $X$, hence is the identity; therefore $v=-1$ creates no missing element other than $0$. A reflection stabilizing $A_H$ must also fix $X$, forcing its axis to be
$(M+1)+(k-1)\equiv M+k\pmod{2k}$. This reflection maps $\{0,\ldots,M\}$ onto $\{k,\ldots,k+M\}$ with $x\mapsto M+k-x$, and stabilises $A_H$ precisely when
\[
M-\bigl(\{0,\ldots,M\}\setminus H\bigr)=H,
\]
equivalently $M-H=\{0,\ldots,M\}\setminus H$.
\end{proof}

For a single swapped hole $H=\{h\}$ with $1\le h\le(k-1)/2$, direct counting gives
\begin{equation}\label{eq:boundary-single}
\partial_{A_{\{h\}}}(d)=
\begin{cases}
d+2, & 1\le d\le h,\\
d, & h+1\le d\le k-1-h,\\
d-2, & k-h\le d\le k-1,
\end{cases}
\end{equation}
and at the remaining nonzero distance $d=k$ one has
$\partial_{A_{\{h\}}}(k)=k=\partial_I(k)$, since $A_{\{h\}}\cap(A_{\{h\}}+k)=\emptyset$. Here and below $d$ in the displayed cases denotes the positive representative $\|d\|\in\{1,\ldots,k-1\}$.

\begin{theorem}[Complete classification for single swapped holes]\label{thm:single-hole}
For $k\ge3$ and $1\le h\le k-2$, the set
$A_{\{h\}}=(I\setminus\{h\})\cup\{h+k\}$ satisfies~\eqref{eq:SP} if and only if
\[
h\notin\{1,k-2\},\qquad
h\ne\frac{k-1}{2},\qquad
(k,h)\notin\{(6,2),(6,3),(7,2),(7,4)\}.
\]

In particular, the set~\eqref{eq:special-A} (with $h=2$) satisfies~\eqref{eq:SP} if and only if $k\ge8$.
\end{theorem}

\begin{proof}
The reflection $e_{k-1,-1}$ sends $A_{\{h\}}$ to $A_{\{k-1-h\}}$, so we may assume $1\le h\le(k-1)/2$. For $h=1$, the reflection $e_{k+1,-1}$ stabilises $A_{\{h\}}$; for $h=(k-1)/2$, the reflection $e_{k-1,-1}$ does. Assume $2\le h<(k-1)/2$. The three circular runs of $A_{\{h\}}$ have distinct lengths $1,h,k-1-h$. A translation preserving $A_{\{h\}}$ must therefore preserve the singleton run $\{h+k\}$ and hence be the identity. A reflection preserving $A_{\{h\}}$ must fix each run setwise; fixing $\{h+k\}$ forces its axis to satisfy $\lambda\equiv2(h+k)\equiv2h\pmod{2k}$, whereas preserving $\{0,\ldots,h-1\}$ forces $\lambda\equiv h-1\pmod{2k}$, which is impossible for $2\le h<(k-1)/2$. Thus no multiplier $w=\pm1$ can occur in a nontrivial stabiliser.

Let $w\in(\Z/2k\Z)^{\times}\setminus\{\pm1\}$ satisfy $e_{u,w}(A_{\{h\}})=A_{\{h\}}$. Then
$\partial_{A_{\{h\}}}(w)=\partial_{A_{\{h\}}}(w^{-1})=3$, by~\eqref{eq:cut-1}. Write $d=\|w\|\in\{3,5,\ldots,k-1\}$. From~\eqref{eq:boundary-single}, $\partial_{A_{\{h\}}}(d)=3$ is possible only in one of two ways:
\begin{align*}
&d=3,\ h=2 &&\text{(second range)},\\
\text{or}\quad &d=5,\quad k-h\le5\le k-1 &&\text{(third range)}.
\end{align*}
The second alternative forces $k\le8$. For $k\ge9$, therefore $\|w\|=\|w^{-1}\|=3$, so $w\equiv\pm3$ and $w^{-1}\equiv\pm3\pmod{2k}$; this would imply $9\equiv\pm1\pmod{2k}$, impossible for $k\ge9$.

For $k=8$, the possibilities are $h=2$ or $h=3$. In the first case $\partial_{A_{\{2\}}}(3)=3$ but $\partial_{A_{\{2\}}}(5)=5$; in the second, $\partial_{A_{\{3\}}}(5)=3$ but $\partial_{A_{\{3\}}}(3)=5$, so the inverse condition fails in both cases. For $k=7$, $h=2$ is the only remaining possibility; direct verification gives the stabilisers $e_{4,11}$ and $e_{6,9}$. For $k=6$, $h=2$ and $e_{0,5}$ stabilises $A_{\{2\}}$. Smaller $k$ produce only the boundary and middle-hole cases already excluded. This proves the classification; the assertion for $h=2$ follows since $(k,2)$ is exceptional only for $k=6,7$, the boundary and middle-hole exclusions do not occur for $k\ge8$, and for $k=3$ the special set is stabilised by $e_{0,5}$ (while at $k=4,5$ it is covered by the boundary or middle-hole exclusions).
\end{proof}

There exist antipodally self-complementary dichotomies with three circular runs of nearly equal length that, nevertheless, have a non-trivial affine stabiliser.

\begin{proposition}[The $(m-1,m,m+1)$ obstruction family]\label{prop:obstruction}
For every integer $m\ge2$, let $k=3m$ and
\[
A=\{0,\ldots,m-1\}\cup\{2m-1,\ldots,3m-1\}
\cup\{4m,\ldots,5m-2\}\subseteq\Z/6m\Z.
\]

Then $A$ has a nontrivial affine stabiliser:
\begin{itemize}
\item $e_{-2m,\,1-2m}(A)=A$ if $m\equiv0\pmod3$;
\item $e_{2m,\,1-2m}(A)=A$ if $m\equiv1\pmod3$;
\item $e_{0,\,1+2m}(A)=A$ if $m\equiv2\pmod3$.
\end{itemize}

In particular, $A$ fails~\eqref{eq:SP} for every $m\ge2$.
\end{proposition}

\begin{proof}
Write uniquely $x=qm+r$ with $q\in\Z/6\Z$ and $0\le r\le m-1$. One checks directly that
\[
x\in A\quad\Longleftrightarrow\quad
\begin{cases}
q\in\{0,2,4\}, & 0\le r\le m-2,\\
q\in\{0,1,2\}, & r=m-1.
\end{cases}
\]

Let $w=1+sm$ with $s\in\{-2,2\}$ and put $u=u_0m$. Then the residue $r$ modulo $m$ is preserved, and the quotient $q$ changes to
\[
q'\equiv (1+sm)q+sr+u_0\pmod6.
\]

For the three choices in the statement, the resulting transformations are:
\[
\begin{array}{c|c|c|c}
m\bmod3 & u/m & w & q'\pmod6\\ \hline
0 & -2 & 1-2m & q-2r-2\\
1 & 2 & 1-2m & -q-2r+2\\
2 & 0 & 1+2m & -q+2r
\end{array}
\]

Each coefficient is even, so the even set $\{0,2,4\}$ is preserved in the columns $0\le r\le m-2$. At $r=m-1$, the expressions reduce respectively to $q$, $-q+2$, and $-q+2$ modulo $6$, all of which map $\{0,1,2\}$ to itself. Thus $x\mapsto wx+u$ stabilises $A$. The displayed multipliers are units modulo $6m$ by the choice of $m\bmod3$, and they are not $1$; hence the stabiliser is nontrivial.
\end{proof}

\section{Auxiliary questions and the endpoint Fourier bound}\label{sec:auxiliary}

\subsection{\texorpdfstring{The Ruzsa-distance bound is sharp at $7k/4$}{The Ruzsa-distance bound is sharp at 7k/4}}

\begin{theorem}\label{thm:ruzsa}
Let $A,B\subseteq\Z/2k\Z$ satisfy
\[
|A|=|B|=k,\qquad A+A=\Z/2k\Z.
\]

Then
\[
|A+B|\ge\frac{7k}{4},
\qquad
|A-B|\ge\frac{7k}{4}.
\]

Moreover, the constant $7/4$ is attained for every $k$ divisible by $4$.
\end{theorem}

\begin{proof}
Let $H=\Per(A)=\{h\in G:A+h=A\}$. We first treat $A+B$. If $A+B=G$, there is nothing to prove. Suppose $A+B\ne G$ and choose $\lambda\notin A+B$. Then $A\cap(\lambda-B)=\emptyset$; since both sets have cardinality $k$, this forces
\[
\lambda-B=\comp A,\qquad B=\lambda-\comp A,
\]
and hence $A+B=\lambda+(A-\comp A)$. By Lemma~\ref{lem:stabiliser} with $v=-1$,
\[
A-\comp A=G\setminus\Per(A)=G\setminus H,
\]
and so
\[
|A+B|=|G|-|H|=2k-|H|.
\]

The same argument with $B$ replaced by $-B$ gives the analogous conclusion for $A-B$.

It remains to bound $|H|$. Let $\pi:G\to G/H$ and put $C=\pi(A)$, $q=|G/H|$. Then $|C|=q/2$ and $C+C=G/H$. Hence $q$ is even and $q\ge8$: for $q=2$ a singleton cannot sum to the whole quotient; for $q=4$ a two-point set has at most three sums; and for $q=6$ a three-point set has $r$ even and $3-r$ odd elements for some $r$, so its odd sums number at most $r(3-r)\le2$, although $\Z/6\Z$ has three odd residues. Therefore $|H|=|G|/q\le2k/8=k/4$, and
\[
|A+B|=2k-|H|\ge2k-\frac{k}{4}=\frac{7k}{4}.
\]

The proof for $A-B$ is identical.

For sharpness, let $k=4h$, so $G=\Z/8h\Z$, let $\rho:G\to\Z/8\Z$ be reduction modulo $8$, and put
\[
C=\{0,1,2,5\}\subseteq\Z/8\Z,\qquad A=\rho^{-1}(C).
\]

Then $|A|=k$ and $C+C=\Z/8\Z$, so $A+A=G$. Let $B=-\comp A$. Direct verification gives
\[
C-\comp C=(\Z/8\Z)\setminus\{0\},\qquad
C+\comp C=(\Z/8\Z)\setminus\{2\}.
\]

Hence $|A+B|=|A-\comp A|=7h=7k/4$ and $|A-B|=|A+\comp A|=7h=7k/4$.
\end{proof}

\begin{corollary}\label{cor:ruzsa-optimal}
Under the hypotheses of Theorem~\ref{thm:ruzsa}, neither $|A+B|$ nor $|A-B|$ can approach $\sqrt2\,k$. The optimal lower constant is $7/4$.
\end{corollary}

\begin{remark}
If $A+B$ misses a point, the proof shows that $B$ must be a translate of $\comp A$ and the only missing part of $A+B$ is a coset of $\Per(A)$. The problem reduces to the largest possible period of a half-sized set with full doubling in a cyclic quotient. The smallest cyclic quotient in which a half-sized subset sums to the whole group is $\Z/8\Z$, where the extremal example $C=\{0,1,2,5\}$ lives.
\end{remark}

\subsection{Exact additive energy of single-hole antipodal sets}

%\begin{proposition}\label{prop:energy-single-hole}
%For all $k\ge3$ and $1\le h\le(k-1)/2$, the additive energy of $A_{\{h\}}$ is
%\begin{equation}\label{eq:energy-single}
%E(A_{\{h\}},A_{\{h\}})
%=\frac23k^3+\left(\frac13-8h\right)k+8h^2+24h.
%\end{equation}

%In particular, for $h=2$ and $k\ge5$,
%\[
%E(A_{\{2\}},A_{\{2\}})
%=\frac23k^3-\frac{47}{3}k+80.
%\]
%\end{proposition}

\begin{proposition}\label{prop:energy-single-hole}
For every \(k\ge3\) and \(1\le h\le k-2\), put
\[
r:=\min(h,k-1-h).
\]

Then
\begin{equation}\label{eq:energy-single}
E(A_{\{h\}},A_{\{h\}})
=\frac23k^3+\left(\frac13-8r\right)k+8r^2+24r.
\end{equation}

In particular, if \(1\le h\le(k-1)/2\), then \(r=h\); for \(h=2\) and
\(k\ge5\),
\[
E(A_{\{2\}},A_{\{2\}})
=\frac23k^3-\frac{47}{3}k+80.
\]
\end{proposition}

\begin{proof}
The reflection \(e_{k-1,-1}\) sends \(A_{\{h\}}\) to
\(A_{\{k-1-h\}}\), so the energy is unchanged when \(h\) is replaced by
\(k-1-h\). We may therefore assume \(1\le r\le(k-1)/2\) and apply the
following computation with \(r\) in place of \(h\).

For any subset $U$ of cardinality $k$,
$E(U,U)=\sum_{d\in\Z/2k\Z}(k-\partial_U(d))^2$. For the half-interval $I$,
\[
E(I,I)=k^2+2\sum_{j=1}^{k-1}j^2=\frac{2k^3+k}{3}.
\]

Using the piecewise formula~\eqref{eq:boundary-single}, and pairing the distances $d$ and $k-d$ for $1\le d\le r$, we obtain
\[
\begin{aligned}
E(A_{\{r\}},A_{\{r\}})-E(I,I)
&=2\sum_{d=1}^{r}
\left[(k-d-2)^2-(k-d)^2+(d+2)^2-d^2\right]\\
&=-8kr+8r^2+24r.
\end{aligned}
\]
%and thus
%\[
%E(A_{\{r\}},A_{\{r\}})-E(I,I)=-8kr+8r^2+24r,
%\]

Adding $E(I,I)$ yields~\eqref{eq:energy-single}, because $E(A_{\{h\}},A_{\{h\}})=E(A_{\{r\}},A_{\{r\}})$.
\end{proof}

\subsection{The endpoint Fourier estimate for the special set}

We now return to the special set~\eqref{eq:special-A} and refine the representation bound to an endpoint estimate.

\begin{lemma}[Affine rigidity of the special set]\label{lem:rigidity}
Let $k\ge 8$ and let $A$ be given by~\eqref{eq:special-A}. If an affine automorphism
$x\mapsto v x+u$ of $\Z/2k\Z$ stabilises $A$, then $v=1$ and $u=0$.
\end{lemma}

%\begin{proof}
%For $k=8,9$, Theorem~\ref{thm:single-hole} shows that $A_{\{2\}}$ satisfies the sumset property; by Lemma~\ref{lem:stabiliser} its affine stabiliser is trivial. Hence assume $k\ge10$ in the remaining argument.

%For $t\in\Z/2k\Z$, put $S(t)=\sum_{a\in A}\zeta^{ta}$. Since
%$A=\{0,\ldots,k-1\}\setminus\{2\}\cup\{k+2\}$, for $t\ne0$ we have
%\[
%S(t)=\frac{1-(-1)^t}{1-\zeta^t}+\bigl((-1)^t-1\bigr)\zeta^{2t}.
%\]

%Thus $S(t)=0$ for even $t\ne0$, while for odd $t$,
%\[
%S(t)=\frac{2}{1-\zeta^t}-2\zeta^{2t}.
%\]

%Put $x=\pi/(2k)$ and $m(t)=\min(t,2k-t)$. For odd $t$,
%\[
%|S(t)|\le\csc(m(t)x)+2.
%\]

%If $m(t)\ge3$, then $|S(t)|\le\csc(3x)+2$, whereas
%$|S(1)|\ge\csc(x)-2$. For $k\ge10$, $0<x\le\pi/20$ and
%\[
%\csc(x)-\csc(3x)
%=\frac{2\cos(2x)}{\sin(3x)}
%\ge\frac{2\cos(\pi/10)}{\sin(3\pi/20)}>4.
%\]

%Hence $|S(1)|>|S(t)|$ for every nonzero $t\not\equiv\pm1\pmod{2k}$. So the maximum of $|S(t)|$ among nonzero frequencies is attained only at $t=\pm1$.

%If $\alpha A+\beta=A$, then $S(t)=\zeta^{t\beta}S(\alpha t)$, so $|S(t)|=|S(\alpha t)|$. Taking $t=1$ and using uniqueness of the maximum gives $\alpha\equiv\pm1\pmod{2k}$. If $\alpha=1$, then $S(1)=\zeta^\beta S(1)$; since $S(1)\ne0$, $\beta=0$. If $\alpha=-1$, the circular run lengths of $A$ are $2$, $k-3$, and $1$. Since $k\ge10$, the unique longest run is $R=\{3,\ldots,k-1\}$. A reflection preserving $A$ must preserve $R$, forcing $\beta=3+(k-1)=k+2$; but then $1\mapsto k+1\notin A$, a contradiction.
%\end{proof}
\begin{proof}
Write
\[
A_{\{2\}}=\{0,1\}\cup\{3,\ldots,k-1\}\cup\{k+2\}.
\]

For $k\ge 8$, a direct check shows that $x=k+2$ is the unique element
of $A_{\{2\}}$ whose two neighbours $x-1$ and $x+1$ both lie outside
$A_{\{2\}}$.

We first show that a multiplier occurring in an affine stabiliser of
$A_{\{2\}}$ must be $\pm1$. By~\eqref{eq:boundary-single} with $h=2$
and $k\ge8$, for a positive representative $d=\|d\|\in\{1,\ldots,k-1\}$,
\[
\partial_{A_{\{2\}}}(d)=3
\quad\Longleftrightarrow\quad
d\in\{1,3\}.
\]

Indeed, the three ranges of~\eqref{eq:boundary-single} give $d+2$ for
$1\le d\le2$, $d$ for $3\le d\le k-3$, and $d-2$ for
$k-2\le d\le k-1$; in the last range $d-2\ge k-4\ge4$ because $k\ge8$.

Suppose $e_{u,v}(A_{\{2\}})=A_{\{2\}}$ with
$v\in(\Z/2k\Z)^{\times}$. Affine invariance of boundary cuts gives
\[
\partial_{A_{\{2\}}}(v)=\partial_{A_{\{2\}}}(v^{-1})=3.
\]

If $v\ne\pm1$, neither $\|v\|$ nor $\|v^{-1}\|$ is $1$, so both are
$3$. Hence $v$ and $v^{-1}$ are each congruent to $\pm3$ modulo $2k$.
Since $vv^{-1}\equiv1\pmod{2k}$, it follows that
$9\equiv1$ or $-9\equiv1\pmod{2k}$, i.e.\ $2k\backslash 8$ or $2k\backslash 10$, which is impossible for $k\ge8$. Therefore $v=\pm1$.

If $v=1$, the translation $x\mapsto x+u$ preserves the unique element
whose two neighbours are outside $A_{\{2\}}$; hence
\[
k+2+u\equiv k+2\pmod{2k},
\]
so $u=0$.

If $v=-1$, the reflection $x\mapsto u-x$ must also fix $k+2$, hence
\[
u-(k+2)\equiv k+2\pmod{2k},
\]
that is, $u\equiv4\pmod{2k}$. But $5\in A_{\{2\}}$ for $k\ge8$, whereas
its image $u-5\equiv-1\pmod{2k}$ does not belong to $A_{\{2\}}$, a
contradiction.

Thus every affine automorphism stabilizing $A_{\{2\}}$ has $v=1$ and
$u=0$, proving the lemma.
\end{proof}

Let $v\in(\Z/2k\Z)^{\times}$, put $B_v=v\cdot\comp A$, and define
\[
r_v(\lambda):=r_{A+B_v}(\lambda),\qquad
E_v(\lambda):=r_v(\lambda)-\frac{k}{2}.
\]

Theorem~\ref{thm:exact-fourier} gives the expansion $r_v(\lambda)=k/2+E_v(\lambda)$.

\begin{theorem}[Endpoint representation bounds]\label{thm:endpoint}
Let $k\ge8$, let $A$ be given by~\eqref{eq:special-A}, and let $v\in(\Z/2k\Z)^{\times}$. If $v\ne-1$, then for every $\lambda\in\Z/2k\Z$,
\[
1\le r_v(\lambda)\le k-1.
\]

Equivalently,
\[
|E_v(\lambda)|\le\frac{k}{2}-1.
\]

In particular, $A+v\cdot\comp A=\Z/2k\Z$ for all $v\ne-1$.
\end{theorem}

\begin{proof}
%Since $\comp A=A+k$ and $v$ is odd, $v\cdot\comp A=vA+k$. Suppose first that $r_v(\lambda)=0$. Then $A\cap(\lambda-v\cdot\comp A)=\emptyset$; both sets have cardinality $k$, hence
%\[
%\lambda-v\cdot\comp A=\comp A.
%\]

%Using $v\cdot\comp A=vA+k$ and $\comp A=A+k$, we get $\lambda-vA=A$. Thus $e_{\lambda,-v}$ stabilises $A$. For $k\ge10$, Lemma~\ref{lem:rigidity} forces $-v=1$ and $\lambda=0$, i.e.\ $v=-1$, contrary to the hypothesis. For $k=8,9$, Theorem~\ref{thm:single-hole} gives trivial affine stabiliser; since $v\ne-1$, the multiplier $-v$ is not $1$, so $e_{\lambda,-v}$ cannot stabilise $A$ either.

%Suppose next that $r_v(\lambda)=k$. Then every element of $A$ gives a representation, so $\lambda-v\cdot\comp A=A$, i.e.
%\[
%\lambda-vA-k=A.
%\]

%Thus $e_{\lambda-k,-v}$ stabilises $A$. The same argument as above yields a contradiction for every $k\ge8$. Since $0\le r_v(\lambda)\le k$, the conclusion follows.

If $A=A_{\{2\}}$, then we have $\comp A = A+k$, while $vk=k$ for every $v\in(\Z/2k\Z)^{\times}$. If $r_{v}(\lambda)=0$, then
\[
A\cap (\lambda-v\cdot \comp A) = \emptyset.
\]

Since both sets have cardinality $k$, it means $\lambda-v\cdot \comp A  = \complement A$, while $v\cdot \comp A = vA+vk=vA+k$. Thus
$\lambda - vA - k = \comp A$ and
\[
\lambda - vA = \comp A + k = A
\]
which means $e_{\lambda,-v}$ stabilises $A$.

If $r_{v}(\lambda) = k$, then every $a\in A$ has a corresponding element in $v\cdot \comp A$, so $\lambda -v\cdot \comp A = A$, i.e.
\[
\lambda - vA-k=A
\]
and now $e_{\lambda-k,-v}$ stabilises $A$. In both cases the affine map has linear part $-v$. If $v\neq -1$, then $-v \neq 1$, and thus the map is not the identity. By the complete single-hole classification, $A$ has a trivial affine stabiliser for every $k\geq 8$, which is contradictory. Therefore $1\leq r_{v}(\lambda)\leq k-1$
for all $v\neq -1$, and subtracting $k/2$ gives $|E_{v}(\lambda)|\leq \frac{k}{2}-1$, as claimed.
\end{proof}

\begin{proposition}\label{prop:endpoint-sharp}
Let $k\geq 8$ and let $A$ be as in Theorem~\ref{thm:endpoint}. Both endpoints are attained, that is:
\[
r_{A+\comp A}(k+2)=1,
\qquad
r_{A+\comp A}(2)=k-1,
\]
and hence
\[
E_1(k+2)=1-\frac{k}{2},
\qquad
E_1(2)=\frac{k}{2}-1.
\]
\end{proposition}

\begin{proof}
We count representations of $k+2$ as $a+b$ with $a\in A$ and $b\in\comp A$. The only such representation is
\[
k+2=1+(k+1),
\]
because for $a=0$ the partner $k+2$ lies in $A$; for $3\le a\le k-1$, the partner $k+2-a$ lies in $\{3,\ldots,k-1\}\subseteq A$; and for $a=k+2$, the partner is $0\in A$.

For $\lambda=2$, the representations are $0+2$ and
\[
a+(2k+2-a)\qquad(3\le a\le k-1),
\]
together with $(k+2)+k$. These are $1+(k-3)+1=k-1$ representations.
\end{proof}

\begin{remark}
For the exceptional multiplier $v=-1$, both endpoints occur: $r_{A-\comp A}(0)=0$ and $r_{A-\comp A}(k)=k$. This is precisely the $v=-1$ case excluded in Theorem~\ref{thm:endpoint}. The estimate is for the exact error $E_v(\lambda)$ in the Fourier expansion, not for the triangle-inequality majorant $\frac{1}{2k}\sum_{\xi\ne0}|S_A(\xi)|\,|S_A(v\xi)|$, which discards cancellation and is generally larger.
\end{remark}

\section{Declaration of generative AI and AI-assisted
technologies in the manuscript preparation process}

The SAIR AI assistant was used during the preparation of this work to help
develop and debug the Lean~4 formalisation, to compare its theorem
statements with the manuscript, and to help identify several corrections
to statements and proofs.  All suggestions and formalised statements were
reviewed and verified by the author, who takes full responsibility for the
mathematical content, the exposition, and any remaining errors.

\end{document}